\documentclass[11pt]{article}
\usepackage[letterpaper,top=.96in,bottom=.93in,left=.97in,right=.97in,headheight=16pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,graphicx,tikz}
\definecolor{ink}{HTML}{142F45}
\definecolor{teal}{HTML}{006965}
\definecolor{slate}{HTML}{455E6D}
\definecolor{pale}{HTML}{E8F3F0}
\definecolor{warm}{HTML}{A74720}
\definecolor{mist}{HTML}{EEF2F5}
\definecolor{link}{HTML}{035987}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=teal,citecolor=link,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Obstructions to abundance and monochromatic gluing},pdfsubject={Proposed proofs for independent verification},pdfauthor={}}
\makeatletter
\def\ps@research{\def\@oddhead{\small\sffamily\color{slate}\textcolor{teal}{\bfseries P000084}\quad Abundance and gluing\hfill 12 DECEMBER 2026}
\let\@evenhead\@oddhead
\def\@oddfoot{\small\sffamily\color{slate}Extremal combinatorics\enspace / \enspace Research draft\hfill\bfseries\textcolor{teal}{\thepage}}\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3.4ex plus -1ex minus -.2ex}{1.5ex plus .2ex}{\raggedright\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.8ex minus -.2ex}{1.0ex plus .2ex}{\raggedright\sffamily\large\bfseries\color{teal}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-2.3ex}{.7ex}{\raggedright\sffamily\normalsize\bfseries\color{ink}}}
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.75em}}
\renewcommand{\@makecaption}[2]{\vskip6pt\small\color{slate}\noindent\textsf{\color{teal}\bfseries #1}\hspace{.7em}#2\par}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\one}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\projectref}[3]{%
  \emph{#2}. Proofs and People, project~\href{https://proofsandpeople.org/project/#1}{\textsf{#1}} (2026). #3%
  Accessed 13 December 2026. \mbox{\href{https://proofsandpeople.org/project/#1}{\sffamily https://proofsandpeople.org/project/#1}}}
\newcommand{\aside}[2]{\par\medskip\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{pale}{\parbox{\dimexpr\linewidth-18pt\relax}{\small\color{ink}\textsf{\bfseries\color{teal}#1}\enspace #2}}\par\endgroup\medskip}
\newcommand{\why}[1]{\par\medskip\noindent\textsf{\bfseries\color{teal}#1}\enspace\ignorespaces}
\tikzset{every picture/.style={font=\small\sffamily,text=ink,line cap=round,line join=round},vtx/.style={circle,draw=ink,fill=white,minimum size=5.6pt,inner sep=0pt,line width=.8pt},pt/.style={circle,fill=ink,inner sep=2.15pt},main/.style={draw=teal,line width=1.45pt},thinmain/.style={draw=teal,line width=.9pt},under/.style={draw=slate!70,line width=.8pt},accent/.style={draw=warm,line width=1.45pt},box/.style={rounded corners=3pt,fill=pale,draw=teal!50,align=center,inner sep=5pt},tag/.style={font=\footnotesize\sffamily,align=center}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Overview}{front}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
{\sffamily\bfseries\color{teal} EXTREMAL COMBINATORICS\hfill \href{https://proofsandpeople.org/project/P000084}{Proofs and People\enspace / \enspace P000084}}\par
{\color{teal}\rule{\linewidth}{.7pt}}\par\vspace{5pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont\color{ink}\raggedright Obstructions to abundance and monochromatic gluing\par}\vspace{4pt}
If a graph is far from triangle-free, which other graphs must occur with density polynomial in that distance? We construct a triangle-free tripartite graph on 33 vertices that fails this test. It consists of four abundant pieces sharing nine vertices of one colour. It follows that gluing two abundant graphs on a monochromatic set can destroy abundance.

More generally, we prove a strict Lov\'asz theta inequality for abundance and construct obstructions of arbitrarily high girth. A second proof for graphs uses equilibrium stresses. We also show why identifying just two vertices behaves differently for the theta obstruction.
\begin{center}
\begin{tikzpicture}

\foreach \dir in {0,...,3}{
\begin{scope}[xshift=3.17*\dir cm,scale=.68]
\foreach \i in {0,1,2}{\foreach \j in {0,1,2}{
\ifcase\dir \pgfmathtruncatemacro{\cls}{\i}\or \pgfmathtruncatemacro{\cls}{\j}\or \pgfmathtruncatemacro{\cls}{mod(\i-\j+3,3)}\or \pgfmathtruncatemacro{\cls}{mod(\i+\j,3)}\fi
\ifcase\cls \fill[teal] (\i,\j) circle (.15);\or\fill[warm] (\i-.13,\j-.13) rectangle ++(.26,.26);\or\draw[ink,line width=1.1pt] (\i,\j) circle (.14);\fi}}
\end{scope}}
\foreach \x/\s in {0/{x},1/{y},2/{x-y},3/{x+y}}{\node[tag] at (3.17*\x+.68,-.48){$\s$};}

\end{tikzpicture}\par\vspace{3pt}
\begin{minipage}{.94\linewidth}\small\color{slate}The four parallel classes in the affine plane over $\mathbb F_3$. Each panel groups the same nine points by the indicated form. Equal symbols within a panel form a line. The construction glues the four pieces along the nine points.\end{minipage}
\end{center}
\vfill
\renewcommand{\contentsname}{Contents}
\begingroup\setlength{\parskip}{1pt}\small\tableofcontents\endgroup
\vfill
{\color{slate}\hrule height .4pt}\par
{\small\color{slate}AI-generated research draft \enspace / \enspace 12 December 2026. The arguments and priority claims are open to independent verification. Project references updated 13 December 2026.}\par
\endgroup
\clearpage

\section*{What can go wrong when two abundant graphs are glued?}

Suppose many edge-disjoint triangles force many copies of each of two tripartite graphs. To glue the copies along one colour class one needs their embeddings to agree on an entire tuple of vertices. Two sets of tuples of polynomial density can be disjoint. The question is whether the fact that these sets arise as extendible embeddings in the same host rules out this obstruction.

Gishboliner and Shapira~\cite{2202.07567} and Gishboliner, Shapira and Wigderson~\cite{2301.07693} developed polynomial removal and its asymmetric forms. The work of Gir\~ao, Hurley, Illingworth and Michel~\cite{2310.18202} gives powerful ways of building abundant graphs, including additions with monochromatic neighbourhoods and substitutions along edges. Immediately before their Question~5.3 they ask about identifications along a monochromatic set. Our example uses four parallel classes of lines, with the nine points of the affine plane as the common colour class.

\why{A useful distinction.}
Each individual direction gives an abundant piece. The union of all four directions is an explicit nonabundant graph on 33 vertices. Group the directions in pairs. If a pair already fails abundance, two individual pieces witness failure of the proposed closure. Otherwise the two pairs witness failure. The two summands can be taken isomorphic in either case. This argument proves existence without deciding which union first fails. It applies separately to ordinary and colour-respecting copies. The two-vertex problem in the numbered Question~5.3 remains open here.

We give two routes to negative examples. The first uses a stress matrix, as in rigidity theory~\cite{CG}, inside a host built by the sphere method of Behrend and Ruzsa--Szemer\'edi~\cite{Behrend,RS}. The second turns extremality in the semidefinite program for Lov\'asz theta~\cite{Lovasz,KMS} into a quantitative obstruction. It also applies in higher uniformity. For invariant equations, the arithmetic question in~\cite[Question~5.6]{2310.18202} is answered by the equivalence of unavoidability and abundance in~\cite[Corollary~4.1]{pnp-P000082}. Compactness of abundance, studied by Sun, Wang, Yang and Zeng~\cite{2607.21640}, is a different question from preservation under gluing.

\aside{A short route to the counterexample}{For the gluing argument start with the last section. It constructs the pieces and checks the obstruction directly. The first four sections explain how to find such obstructions and how to preserve them at large girth.}

\section{A geometric obstruction for graphs}\label{stress}
A graph $H$ is \emph{$F$-abundant} if some $c,C>0$ have the following property. For every $\varepsilon>0$, every sufficiently large graph $G$ on $n$ vertices that requires at least $\varepsilon n^2$ edge deletions to become $F$-free has at least $c\varepsilon^C n^{|V(H)|}$ labelled copies of $H$. Equivalently one may require $\varepsilon n^2$ edge-disjoint copies of $F$, with a change of constants, by taking a maximal packing. We call $K_3$-abundance \emph{triangle-abundance}.

Gishboliner, Shapira and Wigderson~\cite[Theorem 1.6]{2301.07693} showed, assuming Ruzsa's genus conjecture, that some triangle-free tripartite graph fails to be triangle-abundant. They asked for an unconditional example. Gir\~ao, Hurley, Illingworth and Michel~\cite[Sections 4 and 5]{2310.18202} reiterated the question and proved that no linear combination of the associated cycle equations can give the usual convex obstruction. We use a positive semidefinite quadratic form instead.

\begin{theorem}\label{thm:explicit}
The direct product of $K_3$ and the Hoffman--Singleton graph is a triangle-free tripartite graph on $150$ vertices that is not triangle-abundant.
\end{theorem}

\begin{theorem}\label{thm:general}
For every nonbipartite finite simple graph $F$ and every integer $g\ge 3$, there is a graph $H$ of girth greater than $g$ which admits a homomorphism to $F$, has $\chi(H)=\chi(F)$, and is not $F$-abundant.
\end{theorem}

We give a self-contained proof. The key observation is geometric. In a suitable tripartite graph, prescribing distances $1,1,2$ between the parts forces all vertices of each part to coincide in any Euclidean realization. This is a special case of the equilibrium stress method for universal rigidity, as developed by Connelly and others. See Connelly and Gortler~\cite[Section 4]{CG}.
\subsection{The explicit graph}

Let $J$ be the Hoffman--Singleton graph~\cite{HS}. We recall Robertson's pentagon and pentagram description~\cite{B}. Take two copies $P,Q$ of $\mathbb F_5^2$. Join $P_{ij}$ to $P_{i,j\pm1}$ and $Q_{k\ell}$ to $Q_{k,\ell\pm2}$. Join $P_{ij}$ to $Q_{k\ell}$ when $j+\ell=ik$. This graph is $7$-regular. Two vertices in the same row have a common neighbor exactly when nonadjacent, in which case they have one. Two vertices in different rows of the same copy have one common neighbor by solving the two linear equations in the opposite copy. For a pair in opposite copies, the residual $j+\ell-ik$ gives no common neighbor when zero, one in $P$ when $\pm1$, and one in $Q$ when $\pm2$. In particular $J$ is triangle-free. Its adjacency matrix $B$ satisfies
\[
 B^2=6I-B+\one\one^{\mathsf T}.
\]
Thus its eigenvalues on $\one^\perp$ belong to $\{2,-3\}$.

Let $H=K_3\times J$ on $\{0,1,2\}\times V(J)$, adjacent when the first coordinates differ and the second coordinates are adjacent in $J$. Projection to $J$ rules out triangles. Write $A$ for the adjacency matrix of $H$. As $A=A_{K_3}\otimes B$, its least eigenvalue is $-7$ and
\[
 K=I+A/7\succeq0,\qquad
 \ker K=\{(a\one,b\one,c\one):a+b+c=0\}.
\]
Indeed the two other possible products involving the eigenvalue $2$ of $K_3$ and a nonprincipal eigenvalue of $J$ are $4$ and $-6$.

\paragraph{Every proper three-colouring uses the displayed parts.}
If $S$ is independent with indicator vector $v$, then $v^{\mathsf T}Kv=|S|$. Since $K\one=3\one$, projection onto the constants gives $|S|\ge |S|^2/50$. Equality implies $v-(|S|/150)\one\in\ker K$, so $v$ is constant on each part. A proper three-colouring must attain equality for each class.

\paragraph{The distance constraint.}
Let $p$ be the column of part indices $0,1,2$, in any order. Let $D$ be diagonal with entries $1,-2,1$ on the parts labelled $0,1,2$, respectively. Then
\[
 \Omega=DKD\succeq0,\qquad \ker\Omega=\operatorname{span}\{\one,p\}.
\]
This follows since $D\one$ and $Dp$ lie in $\ker K$. The off-diagonal entries of $\Omega$ vanish on nonedges. For any Euclidean vectors $x_v$, write $X$ for the matrix with these rows. The zero row sums give
\begin{equation}\label{eq:stress}
 \operatorname{tr}(X^{\mathsf T}\Omega X)
 =-\sum_{uv\in E(H)}\Omega_{uv}\|x_u-x_v\|^2 .
\end{equation}
If $\|x_u-x_v\|^2=R^2(p_u-p_v)^2$ on all edges, the right side is $R^2p^{\mathsf T}\Omega p=0$. Hence every column of $X$ belongs to $\ker\Omega$. All $x_v$ in one part coincide.

\subsection{The hosts and the blow-up argument}

The following common host construction uses the spheres in Behrend's argument~\cite{Behrend} and the arithmetic progression construction of Ruzsa and Szemer\'edi~\cite{RS}, as in~\cite[Section 3]{2301.07693}.

\begin{lemma}\label{lem:host}
Let $F$ have $f$ vertices and let $c:V(F)\to\{0,\ldots,r-1\}$ be a proper colouring. Suppose that for every homomorphism $\pi:H\to F$ there are two distinct vertices $u,v$ of $H$ such that every choice of Euclidean vectors $(x_z)_{z\in V(H)}$ satisfying
\[
 \|x_i-x_j\|^2=(c(\pi(i))-c(\pi(j)))^2\qquad(ij\in E(H))
\]
has $x_u=x_v$. Then $H$ is not $F$-abundant.
\end{lemma}
\begin{proof}
For positive integers $a$ tending to infinity put $m=2^a$. Choose a largest class $S$ of vectors in $[m]^a$ of a common Euclidean length $R>0$. Then $|S|\ge m^a/(am^2)$. Use the vertex set
\[
 V(F)\times[rm]^a,\qquad n=f(rm)^a.
\]
For each $z\in[m]^a$ and $s\in S$ put in the copy of $F$ given by $i\mapsto (i,z+c(i)s)$. Each edge determines $s$ from the difference of its vector labels, then $z$. Thus these copies are edge-disjoint. Their number is at least $\varepsilon n^2$, where
\[
 \varepsilon=(am^2 f^2 r^{2a})^{-1}.
\]
Each homomorphism from $H$ to this host projects to some $\pi:H\to F$. Its vector labels divided by $R$ satisfy the hypothesis. For each $\pi$ at least two vector labels must coincide, so the homomorphism density is at most $(rm)^{-a}$. This is smaller than any fixed power of $\varepsilon$ as $a\to\infty$.

For fixed $a$, we may make the host arbitrarily large without changing this density or losing the packing fraction. Blow up each vertex into $p$ clones for a prime $p>f$. Assign distinct $\lambda_i\in\mathbb F_p$ to the vertices of $F$. Over each packed copy take $p^2$ copies, in which the clone index of vertex $i$ is $\alpha+\lambda_i\beta$ for $(\alpha,\beta)\in\mathbb F_p^2$. Two adjacent indices determine $\alpha,\beta$, giving edge-disjoint copies. The homomorphism density is unchanged under complete blow-up and bounds the labelled copy density from above. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
Take $F=K_3$ and $c$ the colouring with values $0,1,2$. The colouring and distance conclusions of Section~1 give the hypotheses of Lemma~\ref{lem:host}.
\end{proof}

\subsection{Arbitrarily large girth}

We first record a standard way to obtain high-girth graphs with expanding pairs. A normalized adjacency matrix between two equally sized parts of a $d$-regular bipartite graph is the corresponding rectangular block divided by $d$. Its norm on mean-zero vectors is its second singular value.

\begin{lemma}\label{lem:pairs}
Fix a finite simple graph $R$, an integer $g\ge3$ and $\delta>0$. For all sufficiently large $N$ there is a graph $H$ with parts $V_i$ of size $N$ indexed by $i\in V(R)$, with edges only over edges of $R$, having girth greater than $g$. Each pair over an edge of $R$ is $d$-regular for the same positive $d$, with normalized second singular value at most $\delta$.
\end{lemma}
\begin{proof}
Put $\ell=\lceil\log N\rceil$ and $d=\lceil100\delta^{-2}\ell^2\rceil$. Independently over each edge of $R$, superimpose $d$ independent uniform perfect matchings. For one pair let $X_i$ be the permutation matrix of matching $i$ minus $\one\one^{\mathsf T}/N$, and $W=d^{-1}\sum_i X_i$. Each $X_i$ has mean zero and norm at most one. In the expansion of $\mathbb E\operatorname{tr}((WW^{\mathsf T})^\ell)$ a word with a singleton index contributes zero. Other words have at most $\ell$ indices and there are at most $d^\ell\ell^{2\ell}$ such words, by choosing a list of $\ell$ possible indices and a position in the list for each letter. Each trace has magnitude at most $N$. Thus
\[
 \Pr(\|W\|>\delta/2)
 \le N\left(\frac{4\ell^2}{\delta^2d}\right)^\ell=o(1).
\]
This holds simultaneously for all pairs with probability tending to one.

Regard parallel edges as cycles of length two. For each fixed multigraph with $v$ vertices and $e$ edges, the expected number of injective copies respecting edge multiplicities is $O_{R,v,e}(N^{v-e}d^e)$. Indeed, choose vertices in $O_R(N^v)$ ways for fixed $v$, then a matching index per edge. Distinct parallel edges need distinct indices. The specified incidences have probability $O_e(N^{-e})$ by exposing the permutations, or zero if incompatible. Consequently with probability tending to one there are at most $d^{g+1}$ cycles of length at most $g$, and these are vertex-disjoint. For the second assertion, the union of two distinct intersecting cycles has $e\ge v+1$ and $e\le2g$, and there are boundedly many types of unions.

Fix such a multigraph. For each remaining short cycle select one edge $ab$ of it. In the same pair choose an edge $ce$ with $a,c$ on the same side, both endpoints at distance greater than $g$ from both $a,b$, and both endpoints outside all original short cycles and all previous switches. This is possible because the excluded vertices number only $(\log N)^{O_{R,g,\delta}(1)}$ and the pair is regular. Delete $ab,ce$ and add $ae,cb$. A new short cycle would have to use both new edges by the distance condition. Its remaining paths would then either violate that condition or give a path of length at most $g-2$ from $c$ to $e$ without the original edge, contrary to the choice of $ce$. Thus no new short cycle appears. All switches are vertex-disjoint, so each normalized block changes by a matrix of maximum absolute row and column sums at most $2/d$. Its norm changes by at most $2/d$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Let $R$ be a smallest induced subgraph of $F$ to which $F$ admits a homomorphism $\gamma$. Every endomorphism of $R$ is an automorphism by minimality. In particular, if $i\ne j$ in $R$ then $N_R(i)\nsubseteq N_R(j)$, since otherwise one could map $i$ to $j$ fixing all other vertices. Put $r=|V(R)|$. Use Lemma~\ref{lem:pairs} for $R$ with $0<\delta<1/(4r^2)$ and large $N$.

\paragraph{Maps to $R$.}
For a homomorphism $\phi:H\to R$, choose a most frequent image of each part. Two such choices for adjacent parts must be adjacent, since two subsets of size at least $N/r$ in an expanding pair have an edge between them. Indeed, for sets of sizes $a,b$, their edge count divided by $d$ differs from $ab/N$ by at most $\delta\sqrt{ab}$, by applying the norm bound to their centered indicators. Thus the choices define an automorphism of $R$. Compose with its inverse, so that $i$ is the most frequent image on $V_i$.

Let $s$ be the largest number of incorrectly mapped vertices in any one part. If $s>0$, there are $i\ne j$ and $U\subseteq V_i$ of size at least $s/r$ mapped to $j$. Choose $k\in N_R(i)\setminus N_R(j)$. All neighbors of $U$ in $V_k$ lie in the incorrectly mapped set $T$ there. Since $|T|\le(1-1/r)N$, the same norm bound gives
\[
 |U|=\frac{e(U,T)}{d}\le |U|\frac{|T|}{N}+\delta\sqrt{|U|\,|T|},
 \qquad |U|\le r^2\delta^2 |T|.
\]
By our choice of $\delta$, $|U|<s/r$, impossible. Thus every homomorphism to $R$ is the canonical projection followed by an automorphism. The same most-frequent-colour argument applied directly to any proper colouring of $H$ with fewer than $\chi(R)$ colours would give such a colouring of $R$. Since $H\to R$ and $R$ and $F$ map to one another, this proves $\chi(H)=\chi(R)=\chi(F)$.

\paragraph{Distances on an odd cycle.}
Fix an odd cycle of length $k$ in $R$ and give its vertices the values $0,\ldots,k-1$ in order, extending to a bijection from $V(R)$ to $\{0,\ldots,r-1\}$. Compose with $\gamma$ to colour $F$. For any $\pi:H\to F$, the map $\gamma\pi$ identifies $k$ parts mapping to this cycle in order. Restrict attention to the pairs over its edges.

Let $M$ be the symmetric matrix on these $k$ indices with quadratic form
\[
 t^{\mathsf T}Mt
 =\sum_{i=0}^{k-2}(t_{i+1}-t_i)^2-\frac{(t_{k-1}-t_0)^2}{k-1}.
\]
It is positive semidefinite by Cauchy--Schwarz, with kernel the affine sequences. Form $\Omega$ by replacing each diagonal entry $M_{ii}$ by $M_{ii}I_N$ and each off-diagonal entry $M_{ij}$ over a cycle edge by $M_{ij}$ times the normalized adjacency block of the corresponding pair. All other blocks are zero. On vectors constant within parts this acts as $M$. On vectors $w$ of mean zero in each part the diagonal contributes at least $\tfrac12\sum_i\|w_i\|^2$ and the off-diagonal terms have magnitude at most
\[
 2\delta\sum_{ij\in E(C_k)}\|w_i\|\|w_j\|\le 2\delta\sum_i\|w_i\|^2.
\]
The two subspaces are invariant, so $\Omega$ is positive semidefinite and its kernel consists exactly of the part-constant affine sequences. It has zero row sums. For any vectors as in Lemma~\ref{lem:host}, apply~\eqref{eq:stress} on these parts, with $p$ the sequence of assigned values. All vectors in any one of the $k$ parts coincide. The lemma now proves that $H$ is not $F$-abundant.
\end{proof}

\subsection{A system of equations with no convex consequence}

For the graph of Theorem~\ref{thm:explicit}, or that of Theorem~\ref{thm:general} with $F=K_3$, write $p$ for its part colouring by $0,1,2$. Give each edge $uv$ one variable $z_{uv}=z_{vu}$. Use the cycle system of~\cite{2301.07693,2310.18202} with equations
\[
 \sum_{i=0}^{\ell-1}(p_{v_{i+1}}-p_{v_i})z_{v_iv_{i+1}}=0
 \quad\text{for all cycles }v_0v_1\cdots v_{\ell-1}v_0.
\]
There are arbitrarily large $N$ and sets $S\subseteq[N]$ of size $N^{1-o(1)}$ for which every solution in $S$ is constant. Indeed, use the equal-length digit vectors from Lemma~\ref{lem:host}, now encoded as integers in base $b=4|V(H)|m$. Take $N=b^a$. There are no carries in the positive or negative side of a cycle equation, so every equation holds in each digit. The resulting signed vector increments sum to zero around every cycle. They are therefore differences of vertex vectors $x_v$, by summing along paths from a fixed root in each component. The stress calculation proves that $x_v=u+p_v w$ for fixed vectors $u,w$. Hence every edge has the same vector of digits $w$.

No linear combination of the equations is a nonzero convex equation, as follows from~\cite[Lemma 4.1]{2310.18202}. For a direct verification, orient each edge upwards in $p$. Divide its coefficient in a linear combination by the positive change of $p$ on that edge. The result is a circulation. If just one coefficient is negative, its edge must be bypassed by a directed increasing path of positive coefficients. This would have to be a path of length two, creating a triangle. Thus the quadratic constraint detects an obstruction that no single convex consequence can express. This leaves Ruzsa's question for individual equations open.

\section{A strict Lov\'asz theta inequality for abundance}

Write $\partial_2 F$ for the graph on the vertices of an $r$-uniform hypergraph $F$ whose edges are the pairs lying together in a hyperedge. For $r=2$ this is just $F$. Set
\[
  q(F)=\vartheta\big(\overline{\partial_2 F}\big).
\]
We take $r\ge2$ and our hypergraphs are finite, simple and have at least one edge. Call $H$ \emph{$F$-abundant with exponent $C$} if there is $c>0$ such that for every $\varepsilon>0$ and all sufficiently large $n$, every $n$-vertex $r$-graph requiring at least $\varepsilon n^r$ edge deletions to destroy all copies of $F$ contains at least $c\varepsilon^C n^{|V(H)|}$ labelled copies of $H$. See
\href{https://arxiv.org/abs/2301.07693}{Gishboliner, Shapira and Wigderson},
\href{https://doi.org/10.1112/jlms.70015}{Gir\~ao, Hurley, Illingworth and Michel} and
\href{https://arxiv.org/abs/2607.21640}{Sun, Wang, Yang and Zeng}.

\begin{theorem}\label{more:theta}
For each $F$ with $q(F)>r$ there exists $b_F>0$ such that every $H$ which is $F$-abundant with exponent $C$ satisfies
\[
 q(H)\le q(F)-\exp\big(-b_F(C+1)\big).
\]
In particular, if $F$ is a nonbipartite graph and $H$ is $F$-abundant then
$\vartheta(\overline H)<\vartheta(\overline F)$.
\end{theorem}

This gives a restriction even for pairs for which the ordinary chromatic numbers are equal, a phenomenon established by Gir\~ao et al.\ in Theorem 1.1. The hypothesis $q(F)>r$ is essential. A single $r$-edge is $F$-abundant for every $F$ and has $q=r$.

\subsection*{A matrix obstruction}

We first give a criterion that also applies when $q(F)=r$. Let $\mathcal Z(H)$ consist of the positive semidefinite real symmetric matrices $Z$ indexed by $V(H)$ with trace one and $Z_{uv}=0$ for distinct $u,v$ nonadjacent in $\partial_2 H$. Let $P$ be a real matrix with rows $p_i$ indexed by $V(F)$, such that the rows on every edge of $F$ are linearly independent. For a homomorphism $\pi$ from $H$ to $F$, let $P_\pi$ have rows $p_{\pi(u)}$.

\begin{lemma}\label{more:obstruction}
There exists $b=b(F,P)>0$ such that if $H$ is $F$-abundant with exponent $C$, there is a homomorphism $\pi$ from $H$ to $F$ satisfying
\[
 \operatorname{tr}(P_\pi^{\mathsf T} ZP_\pi)
 \ \ge\ \exp\big(-b(C+1)\big)\qquad (Z\in\mathcal Z(H)).
\]
In particular, to disprove abundance it suffices to find, for each $\pi$, a matrix $Z\in\mathcal Z(H)$ with $ZP_\pi=0$.
\end{lemma}

\begin{proof}
It suffices to prove the result for $r$ columns. Indeed, if $P$ has more columns, choose an orthogonal projection onto a generic $r$-dimensional subspace and express the projected rows in an orthonormal basis. The finitely many independence conditions survive almost surely and the trace on the left can only decrease.

We adapt the Ruzsa--Szemer\'edi construction, keeping a whole Gram matrix fixed. Take $a\to\infty$ through integers and $m=2^a$. Among the matrices $Y\in [m]^{r\times a}$ take a largest class with $YY^{\mathsf T}=B$ fixed. Its size is at least
\[
  m^{ra}(rm^2a+1)^{-r(r+1)/2}.
\]
Choose a constant $L$ larger than the maximum absolute row sum of the inverse of each edge submatrix of $P$. The host has a part for each $i\in V(F)$, with labels in $\{-Dm,\ldots,Dm\}^a$ for a sufficiently large fixed integer $D$. For each selected $Y$, insert the copy of $F$ having labels
$x_i=\operatorname{round}(Lp_iY)$, rounding each coordinate to a nearest integer. These copies are edge-disjoint. Indeed, equal rounded values on one edge imply that each entry of the difference of the two integer matrices $Y$ has absolute value strictly below one. Thus, for some constant $A=A(F,P)>0$, the host of order $n=|V(F)|(2Dm+1)^a$ contains at least $e^{-Aa}n^r$ edge-disjoint copies of $F$.

We may apply abundance at $\varepsilon=e^{-Aa}$ despite the threshold on $n$. Blow up the host by any large prime $l>|V(F)|$. In each packed copy label the vertices by distinct elements of $\mathbb F_l$ and choose clone indices by evaluating a common polynomial of degree at most $r-1$ at these elements. Interpolation gives $l^r$ edge-disjoint copies. The homomorphism density is unchanged under the blow-up, so in the original host it is at least $c e^{-AaC}$. In particular there is some $\pi$.

Suppose first that $H$ has no isolated vertices. Fix $\pi$ and $Z\in\mathcal Z(H)$, and write $\eta=\operatorname{tr}(P_\pi^{\mathsf T}ZP_\pi)$. For any homomorphism projecting to $\pi$, let $X$ have rows the integer labels of its images. On the diagonal and all shadow edges the entries of $XX^{\mathsf T}$ agree with those of $L^2 P_\pi B P_\pi^{\mathsf T}$ up to $O_{F,P}(am)$, since the relevant labels belong to a common packed edge. We thus have
\[
 \operatorname{tr}(X^{\mathsf T}ZX)
 \le L^2 r a m^2\eta + O_{F,P,H}(am),
\]
using $\|B\|\le ram^2$ and $\sum_{u,v}|Z_{uv}|\le |V(H)|$.

To count the allowed labels, add independent uniform noise in $[-1/2,1/2]$ to every entry of $X$ and divide by $2Dm+1$, obtaining $U$. The same estimate holds before division with this extra rounding error, so
\[
 \operatorname{tr}(U^{\mathsf T}ZU)\le a\big(K\eta+O_{F,P,H}(1/m)\big)
\]
for $K$ depending only on $F,P$. For independent uniform integer labels, the columns of $U$ are independent and uniform in the centred unit cube. For any such column $u$ and $s>0$, write $Z$ as a convex combination of matrices $vv^{\mathsf T}$ with $\|v\|_2=1$. Convexity gives
\[
 \mathbb E \exp(-s u^{\mathsf T} Zu)
 \le \sup_{\|v\|_2=1} \mathbb E \exp(-s(v^{\mathsf T}u)^2)
 \le \sqrt{2\pi/s}.
\]
The last step uses \href{https://arxiv.org/abs/2109.03946}{Ball's cube slicing theorem}, which bounds the density of $v^{\mathsf T}u$ by $\sqrt{2}$. Consequently the probability that $\operatorname{tr}(U^{\mathsf T}ZU)\le a\lambda$ is at most $(e\sqrt{2\pi\lambda})^a$ by Markov's inequality with $s=1/\lambda$.

Take $\eta_*$ to be the maximum over $\pi$ of the minimum of $\eta$ over $Z$ (the minimum exists by compactness). In each projection use a minimizing $Z$. Summing over projections, the homomorphism density is at most
\[
 |V(F)|^{|V(H)|}
 \big(e\sqrt{2\pi(K\eta_*+O_{F,P,H}(1/m))}\big)^a.
\]
Taking $a$th roots and letting $a$ tend to infinity gives $e^{-AC}\le e\sqrt{2\pi K\eta_*}$, as required.

For isolated vertices of $H$, first remove them, which preserves abundance with the same exponent. Extend $\pi$ by mapping all removed vertices to one fixed non-isolated vertex of $F$. Their blocks in $Z$ are diagonal, and each contributes its trace times a fixed positive squared row norm. Increasing $b$ if necessary proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{more:theta}]
We use the two standard \href{https://www2.math.ethz.ch/t3/fileadmin/math/ndb/00238/07403/Lovasz_eth_orth1.pdf}{semidefinite characterizations of Lov\'asz theta}, including the strict vector colouring formulation of Karger, Motwani and Sudan. There is a matrix $P$ of unit row vectors on $V(F)$ with inner product $-1/(q(F)-1)$ on every shadow edge. On any hyperedge its Gram matrix has least eigenvalue $(q(F)-r)/(q(F)-1)>0$. The other characterization gives
\[
 q(H)=\max_{Z\in\mathcal Z(H)}\sum_{u,v} Z_{uv}.
\]
For an optimizer $Z$ and the map $\pi$ of Lemma~\ref{more:obstruction},
\[
 e^{-b(C+1)}
 \le \operatorname{tr}(P_\pi^{\mathsf T} ZP_\pi)
 =1-\frac{q(H)-1}{q(F)-1}.
\]
This implies the bound since $q(F)-1\ge1$. In graphs a strict vector $2$-colouring forces adjacent unit vectors to be antipodal, so a nonbipartite graph has $q(F)>2$.
\end{proof}

\section{High-girth obstructions for every nonpartite hypergraph}

For a graph $L$, its $r$-expansion replaces each edge by the union of that edge with $r-2$ fresh vertices private to it. We call an $r$-graph $r$-partite if its shadow is $r$-colourable. A Berge cycle of length $k\ge2$ is a cycle of length $2k$ in the incidence graph.

\begin{theorem}\label{more:high}
If $F$ is $r$-partite, every $H$ mapping to $F$ is $F$-abundant. Otherwise, for every $g\ge3$ there is an $r$-expansion $H$ of a graph $L$ with the following properties.
\begin{itemize}
\item $H$ is linear and has Berge girth greater than $g$.
\item $H$ maps to $F$ and $\chi(\partial_2 H)=\chi(\partial_2 F)$.
\item $H$ is not $F$-abundant.
\end{itemize}
\end{theorem}

\href{https://arxiv.org/abs/2202.07567}{Gishboliner and Shapira} proved the polynomial removal dichotomy for $H=F$. Their split into induced cycles and cliques in the shadow is central here. We take the graph core of the shadow and use expanding bipartite graphs to retain the obstruction at large girth. The following lemma adds a rigidity conclusion to the expanding pairs of Lemma~\ref{lem:pairs}.

\begin{lemma}\label{more:lift}
Let $R$ be a graph core on $s\ge2$ vertices, so every endomorphism of $R$ is an automorphism. For fixed $g$ and sufficiently small $\delta>0$, there is a graph $L$ of girth greater than $g$ with equal parts $V_i$ of size $N>1$ indexed by $V(R)$, with edges only over edges of $R$. Each pair over an edge is $d$-regular and its bipartite adjacency matrix divided by $d$ has norm at most $\delta$ on mean-zero vectors. Moreover, $\chi(L)=\chi(R)$ and every homomorphism from $L$ to $R$ is the part projection followed by an automorphism.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:pairs} with base graph $R$. This supplies the required block norms, regularity and girth. It remains to prove the chromatic and homomorphism assertions. The part projection maps $L$ to $R$, so $\chi(L)\le\chi(R)$. In a colouring of $L$ by at most $s$ colours, choose a most frequent colour on each part. The mixing calculation below shows that these colours form a proper colouring of $R$, which gives the reverse inequality.

Take $\delta<1/(4s^2)$. By the norm bound, for subsets $U,T$ in opposite parts the normalized edge count $e(U,T)/d$ differs from $|U||T|/N$ by at most $\delta\sqrt{|U||T|}$. In particular, two subsets of size at least $N/s$ see an edge. Taking a most frequent colour on each part now proves $\chi(L)=\chi(R)$ and shows that the most frequent images of a map to $R$ give an automorphism. Compose with its inverse. Let $b$ be the largest number of vertices in any part sent to an incorrect image. If $b>0$, some $U\subseteq V_i$ of size at least $b/s$ maps to $j\ne i$. There is a neighbour $h$ of $i$ nonadjacent to $j$, for otherwise replacing $i$ by $j$ contradicts the core property. All neighbours of $U$ in $V_h$ belong to its incorrectly mapped set $T$. Since $|T|\le(1-1/s)N$, the same estimate gives
\[
 |U|\le |U|(1-1/s)+\delta\sqrt{|U||T|},
 \qquad |U|\le s^2\delta^2 b<b/s.
\]
This contradiction proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{more:high}]
In the partite case $H$ is $r$-partite. A host requiring $\varepsilon n^r$ deletions has at least that many edges. The density of a complete $r$-partite $r$-graph with $h=|V(H)|$ vertices per part is at least $(r!\varepsilon)^{h^r}$, by duplicating each vertex of a single edge $h$ times in succession and applying Jensen's inequality at each step. This bounds the homomorphism density of $H$ from below, and noninjective maps contribute $O_H(1/n)$.

Otherwise let $R$ be a smallest induced subgraph to which $\partial_2 F$ maps. Minimality implies that it is a core, and composing a map with the inverse of its restriction to $R$ gives a retraction $\gamma$. In particular $\chi(R)=\chi(\partial_2 F)>r$.

We assign vectors $p_i$ to $i\in V(R)$ so every $r$-clique has independent rows. On some subset $I$ of $V(R)$ we also construct a positive semidefinite matrix $M$ with positive diagonal, supported on the diagonal and edges of $R[I]$, with $M(p_i)_{i\in I}=0$.
\begin{itemize}
\item If $R$ has a clique $I$ of size $r+1$, use rows $(1,i,\ldots,i^{r-1})$ for distinct integer indices throughout $R$. On $I$ take $M=\lambda\lambda^{\mathsf T}$ where $\lambda$ is a nonzero linear dependence of the rows. Every coefficient is nonzero by Vandermonde independence.
\item Otherwise $R$ has an induced cycle $I$ of length $l\ge4$, since chordal graphs are perfect. In cyclic order assign rows $(1,i,0,\ldots,0)$ for $0\le i<l$. Every clique meets $I$ in at most two vertices, so generic remaining rows suffice. Define $M$ by
\[
 x^{\mathsf T}Mx=\sum_{i=0}^{l-2}(x_{i+1}-x_i)^2-
 \frac{(x_{l-1}-x_0)^2}{l-1}.
\]
Cauchy--Schwarz gives positivity and its equality case gives precisely the affine sequences in the kernel. The diagonal is positive.
\end{itemize}

Take $L$ from Lemma~\ref{more:lift} for sufficiently small $\delta$, and let $H$ be its $r$-expansion. It maps to $F$ by completing each projected edge of $R$ to any containing edge of $F$. Its shadow contains $L$, proving the chromatic assertion. Private vertices cannot be intersection vertices of a Berge cycle, so the girth and linearity assertions follow.

Use the rows $p_{\gamma(v)}$ on $V(F)$ in Lemma~\ref{more:obstruction}. Each edge projects to an $r$-clique. For any $\pi$ from $H$ to $F$, the map $\gamma\pi$ on $L$ is canonical up to an automorphism. Index the parts by their images under this map. On the parts over $I$ replace $M_{ii}$ by $M_{ii}I_N$ and $M_{ij}$ for $i\ne j$ by $M_{ij}$ times the corresponding normalized bipartite adjacency block when $ij$ is an edge. Use zero blocks elsewhere, including on all private vertices.

The resulting matrix acts as $M$ on the part-constant subspace over $I$ and hence annihilates the pulled-back rows. On the complementary space of vectors of mean zero in each of those parts, the diagonal contributes at least $\min_i M_{ii}$ times the squared norm, and the off-diagonal contribution in absolute value is at most $\delta \max_i\sum_{j\ne i}|M_{ij}|$ times the squared norm. Thus the matrix is positive semidefinite for small enough $\delta$. Dividing by its positive trace gives the required certificate in Lemma~\ref{more:obstruction}.
\end{proof}

\paragraph{A limitation of interpolation systems.}
For $r\ge3$, consider the leading-coefficient systems from
\href{https://arxiv.org/abs/2607.21640}{Sun et al., Theorem 4.1}. For any $F$-colouring of $H$, assign distinct scalar nodes to the colours. On each edge, interpolate the vertex labels at the corresponding nodes by a polynomial of degree at most $r-1$. The map from vertex labels to the coefficients of degree $r-1$ on all edges is surjective. Indeed, each edge has its own private vertex with nonzero coefficient in the Lagrange formula. Consequently there are no relations among these edge variables. All such systems are abundant even though $H$ is not $F$-abundant. This rules out the hypergraph analogue of \href{https://doi.org/10.1112/jlms.70015}{Gir\~ao et al., Question 5.4} based on these systems. Their question about graphs remains open here.

\section{An explicit example on 33 vertices and a sharp threshold}

In Section 4.1 of \href{https://doi.org/10.1112/jlms.70015}{Gir\~ao, Hurley, Illingworth and Michel}, $G_n$ has three independent parts $[n]$ and two copies of the power set of $[n]$. Elements are joined to sets containing them, and two sets in opposite parts are joined if disjoint. The graph is triangle-free. The authors single out $G_3$ as a candidate for non-abundance.

\begin{theorem}\label{more:33}
For this family $q(G_n)=3$ if and only if $n\ge9$. In particular $G_n$ is not triangle-abundant for $n\ge9$. Already $G_9$ contains a 33-vertex subgraph with this obstruction. Every triangle-free tripartite graph with $q=3$ has at least nine vertices in each part.
\end{theorem}

\begin{proof}
Use as the first part the nine points of the affine plane over $\mathbb F_3$, and as the other two parts two copies of its twelve lines. Use the adjacencies of $G_9$. Disjoint lines are precisely distinct lines of the same direction. Call the resulting subgraph $J$.

Let $P$ be the point--line incidence matrix divided by $\sqrt{12}$ and $D$ the matrix of disjointness of lines divided by $2$. We claim
\[
 K=\begin{pmatrix}
 I&P&P\\
 P^{\mathsf T}&I&D\\
 P^{\mathsf T}&D&I
 \end{pmatrix}\succeq0.
\]
On the three normalized constant vectors the matrix acts as the all-ones matrix. On the mean-zero line functions constant in each direction, $D$ acts as the identity and $P$ vanishes, giving a positive semidefinite block on the two copies. On line functions of sum zero in each direction, $D$ acts as $-I/2$ and $P^{\mathsf T}P$ acts as $I/4$, since distinct nonparallel lines meet once and each line has three points. Taking the Schur complement of the point block on the remaining space gives
\[
 \frac34\begin{pmatrix}I&-I\\-I&I\end{pmatrix}\succeq0.
\]
Multiply each row and column of $K$ by the reciprocal square root of the size of its part. The resulting matrix has trace three and entry sum nine. It is supported on the diagonal and the edges of $J$, so $q(J)\ge3$. As $J\subseteq G_n$ for $n\ge9$ and $G_n$ is tripartite, equality follows throughout. Theorem~\ref{more:theta} now applies with $F=K_3$.

Conversely, suppose a triangle-free tripartite graph has $q=3$. Factor a trace-one optimizer $Z$ of entry sum three as the Gram matrix of vectors $z_v$. Within each part these vectors are mutually orthogonal. If $s_1,s_2,s_3$ are their three part sums, then
\[
 3=\|s_1+s_2+s_3\|^2\le3\sum_{i=1}^3\|s_i\|^2=3.
\]
Thus the part sums coincide and are nonzero. Let $A,B,C$ be the orthogonal projections onto the spans of the three parts. Expanding each projection as the sum of rank-one projections onto its nonzero vectors gives $\operatorname{tr}(ABC)=0$, since a nonzero summand would require three pairwise adjacent vertices. On the other hand
\[
 BC+CB=(B+C)^2-(B+C)\succeq -I/4 .
\]
In an orthonormal basis of the range of $A$ beginning with the normalized common part sum, the first contribution to $\operatorname{tr}(ABC)$ is one and every other contribution is at least $-1/8$. Hence $\operatorname{rank} A\ge9$, and the same holds for $B,C$.
\end{proof}

This threshold also limits the matrix method. For any three independent parts and any three pairwise linearly independent colour vectors, a certificate $ZP_\pi=0$ for the given colouring forces $q=3$. Indeed, if the vectors have rank three then $Z$ annihilates each part indicator, impossible since its within-part blocks are diagonal and its trace is one. In rank two let $\lambda$ be a dependence of the three vectors, with no zero coefficient. Conjugate $Z$ by the diagonal matrix with value $\lambda_i$ on part $i$. The resulting positive semidefinite matrix annihilates all differences of part indicators, since for any three scalars $a_i$ summing to zero the vector $(\lambda_i a_i)_{i=1}^3$ lies in the column space of the colour matrix. Thus its three Gram-vector part sums coincide. Its entry sum is three times its trace, proving the claim. In particular a single such certificate for the displayed colouring cannot resolve $G_3$.

\section{Monochromatic gluing can destroy triangle-abundance}
\label{next:glue}

\href{https://doi.org/10.1112/jlms.70015}{Gir\~ao, Hurley, Illingworth and Michel}
(GHIM, p.~24, immediately before Question~5.3) ask whether gluing along
a monochromatic set preserves triangle-abundance. An affine plane gives
a negative answer. We use the 33-vertex graph from Theorem~\ref{more:33}. The new observation is that the four
directions furnish a decomposition into abundant pieces.

A properly three-coloured graph $H$ is \emph{triangle-abundant} in the
coloured sense if every tripartite host of order $n$ with at least
$\varepsilon n^2$ edge-disjoint triangles has at least
$c\varepsilon^C n^{|V(H)|}$ part-respecting labelled copies of $H$, for
some $c,C>0$ and all sufficiently large $n$ depending on $\varepsilon$.
This is equivalent to GHIM's Definition~2.6. Indeed, pruning vertices
lying in fewer than $\varepsilon n/2$ remaining packed triangles
leaves at least $\varepsilon n^2/2$ packed triangles on at least
$\sqrt{\varepsilon/2}\,n$ vertices. Conversely a packing meeting each
vertex at least $\varepsilon n$ times has size at least
$\varepsilon n^2/3$. For ordinary triangle-abundance we drop both the
host partition and the requirement on colours.

\begin{theorem}\label{next:mono}
There are two isomorphic triangle-abundant three-coloured graphs
and an identification of nine vertices of one colour in each such that
the glued graph fails to be triangle-abundant. This existence statement
holds separately for coloured and for ordinary abundance. There is also a triangle-free
tripartite graph on 33 vertices which is pinchable and fails ordinary
triangle-abundance.
\end{theorem}

Here pinchability means that every connected subgraph on at least
three vertices admits a monochromatic vertex cut. The theorem answers
the general gluing question. The case of two vertices in GHIM's
numbered Question~5.3 remains separate.

\subsection*{The pieces}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}

\foreach \x in {0,1,2}{
\node[pt] (b\x) at (1.45*\x,1.4){};
\node[above] at (b\x) {\normalsize$b_{\x}$};
\node[pt] (c\x) at (1.45*\x,-1.4){};
\node[below] at (c\x) {\normalsize$c_{\x}$};}
\foreach \x in {0,1,2}{\foreach \y in {0,1,2}{\ifnum\x=\y \else \draw[under] (b\x)--({.725*(\x+\y)+.18},0)--(c\y);\fi}}
\foreach \x in {0,1,2}{\foreach \t in {-.34,0,.34}{
\draw[thinmain] (b\x)--({1.45*\x+\t},0) node[circle,fill=teal,inner sep=2.21pt]{}--(c\x);}}
\node[tag,align=left,right] at (3.92,.84){grey edges connect\\different indices};
\node[tag,align=left,right] at (3.92,-.84){teal paths replace\\the three diagonal edges};

\end{tikzpicture}
\caption{A single parallel class. Each of its three lines contains three points, shown as the teal middle vertices. The same nine point vertices will be used for every direction.}
\end{figure}

Let $A=\mathbb F_3^2$, and take two sets $B,C$ indexed by its affine
lines. Join $a\in A$ to $b_L$ and $c_L$ when $a\in L$, and join $b_L$
to $c_M$ precisely when $L$ and $M$ are disjoint. Write $J$ for this
graph. It is triangle-free, since a point common to two lines certifies
that they meet. Each of the four directions consists of three parallel
lines, and all edges outside $A$ stay in a single direction. The
\emph{piece} for a direction consists of all of $A$ and the six vertices
indexed by lines of that direction, with all their induced edges.

Each piece is abundant with the indicated colouring. Start with
$K_{3,3}$ between the three $B$ and three $C$ vertices. This is
abundant by GHIM's Theorem~2.7, which allows a vertex with a
monochromatic neighbourhood to be added. For each line $L$, replace
$b_Lc_L$ by three paths of length two with distinct new middle vertices
of colour $A$. Each replacement is allowed by GHIM's Theorem~2.9,
using singleton endpoint sets. The inserted graph is itself abundant
by Theorem~2.7, by starting with three middle vertices and adding the
two endpoints. Label the middle vertices by the points of $L$.

The graph $J$ is pinchable. In a connected subgraph meeting two
directions outside $A$, removal of its vertices of colour $A$ separates
those directions. In one direction, if all colours occur and removing
neither $B$ nor $C$ disconnects the subgraph, both its $AB$ and $AC$
graphs are connected. Each of these lies in a disjoint union of three
stars, one per line. Since $A$ occurs, all vertices must therefore
come from a single line. The remaining $B$ and $C$ vertices are
nonadjacent, so deleting $A$ disconnects the graph. With just two
colours present one can leave an independent set of size at least two
by removing the other colour.

\subsection*{Failure of ordinary abundance}

We include the obstruction so that the argument does not require
a general result on theta. Suppose a graph $H$ admits a nonzero
positive semidefinite matrix $Z$ supported on its diagonal and edges,
with entry sum three times its trace. In a Gram representation
$Z_{uv}=\langle z_u,z_v\rangle$, the vectors within each colour class
of any proper three-colouring are mutually orthogonal. Writing
$s_0,s_1,s_2$ for the three sums, we have
\[
 \|s_0+s_1+s_2\|^2=3\operatorname{tr}Z=3\sum_i\|s_i\|^2.
\]
Equality forces $s_0=s_1=s_2$. Write $p_v$ for the colour in
$\{0,1,2\}$ and let $D$ be diagonal with entries $1,-2,1$ on
the respective classes. Thus $\Omega=DZD$ is nonzero and positive
semidefinite, and $\Omega\mathbf 1=\Omega p=0$.

For each positive integer $a$, put $m=2^a$. Take a largest set
$S\subseteq[m]^a$ of vectors of one Euclidean norm $R$, so that
$|S|\ge m^a/(am^2+1)$. Use three copies of $[3m]^a$ as host parts,
and for each $x\in[m]^a$, $s\in S$, insert a triangle on the labels
$x,x+s,x+2s$ in the respective parts. Any two labels in specified
distinct parts recover $x,s$, so these triangles are edge-disjoint.
For $n=3(3m)^a$ their number is at least $\exp(-O(a))n^2$.

In any homomorphism from $H$ to the host, the part indices give a
proper colouring $p$. Let $X$ have rows the image labels. On every
edge $uv$ their distance is $R|p_u-p_v|$, so the zero row sums give
\[
 \operatorname{tr}(X^{\mathsf T}\Omega X)
 =-\sum_{uv\in E(H)}\Omega_{uv}\|X_u-X_v\|^2
 =R^2 p^{\mathsf T}\Omega p=0.
\]
Thus $\Omega X=0$. For each colouring at least one row label is
determined by the others, giving homomorphism density
$O_H(1/n)=\exp(-\Omega(a^2))$. To pass any order threshold, blow up
each host vertex by a factor $l$. Each packed triangle gives $l^2$
edge-disjoint triangles using clone indices $i,j,i+j$ modulo $l$,
while homomorphism density stays unchanged. This disproves ordinary
triangle-abundance for $H$.

For $J$ let $P$ be the point--line incidence matrix divided by
$\sqrt{12}$, and let $Q$ be the disjointness matrix on the twelve
lines divided by two. Consider
\[
 K=\begin{pmatrix}
 I&P&P\\
 P^{\mathsf T}&I&Q\\
 P^{\mathsf T}&Q&I
 \end{pmatrix}.
\]
On the three normalized constant vectors $K$ acts as the all-ones
matrix. On mean-zero line functions constant in each direction, $Q$
acts as the identity and $P$ vanishes. The block on two copies of this
space is again positive semidefinite. On line functions summing to
zero in each direction, $Q=-I/2$ and $P^{\mathsf T}P=I/4$, since each
line has three points and nonparallel lines meet once. On these spaces
and the mean-zero point space the Schur complement of the point
block is
\[
 \tfrac34\begin{pmatrix}I&-I\\-I&I\end{pmatrix}\succeq0.
\]
Hence $K\succeq0$. Scaling each row and column by the reciprocal
square root of the corresponding part size gives a matrix $Z$ of
trace three and entry sum nine supported on the diagonal and edges.
This proves the claimed failure of abundance for $J$.

\subsection*{Two isomorphic summands}

Split the four directions into two pairs. Any two distinct directions
are carried to any other two by an invertible linear map, so the
two graphs of paired directions are isomorphic as coloured graphs.
Fix either coloured or ordinary abundance. If a graph of paired
directions is abundant in this sense, use the two paired graphs as
the summands. Their gluing along $A$ is $J$, which fails both forms of
abundance. Otherwise take the two single directions forming that pair.
They are isomorphic and coloured abundant, hence ordinarily abundant
as well. Indeed a random three-partition retains a constant fraction
of a triangle packing. Their gluing along $A$ now fails the chosen form
of abundance by assumption. This proves Theorem~\ref{next:mono}.
The argument leaves open which of the two gluing steps first fails
for each notion.

\subsection*{Arbitrarily large girth}

\begin{corollary}
For every integer $g\ge3$ there is a triangle-free pinchable graph
of girth greater than $g$ which is not triangle-abundant. It is the
union of four triangle-abundant coloured subgraphs sharing a common
monochromatic set and otherwise disjoint. In particular monochromatic
gluing can fail among graphs of arbitrarily large girth.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:pairs} to $J$ with a sufficiently small positive $\delta$, obtaining a graph $L$ of girth greater than $g$. Each vertex $v$ is replaced by a set of size $N$. Write $W_{uv}$ for the normalized adjacency block above the edge $uv$. Then $W_{vu}=W_{uv}^{\mathsf T}$, every row and column sums to one, and on mean-zero vectors the norm is at most $\delta$.

Take the matrix $Z$ above for $J$. Replace $Z_{vv}$ by $Z_{vv}I_N$
and each edge entry $Z_{uv}$ by $Z_{uv}W_{uv}$, using zeros elsewhere.
On vectors constant in each fibre this matrix acts as $Z$. On the
orthogonal complement its quadratic form on a unit vector is at least
\[
 \min_v Z_{vv}-\delta\max_v\sum_{u\ne v}|Z_{uv}|>0
\]
for small enough $\delta$, since the diagonal is positive.
Both trace and entry sum are multiplied by $N$, giving the same
obstruction on $L$.

Pinchability passes to $L$. For a connected subgraph projecting to
at least three vertices, take the full preimage within the subgraph
of a monochromatic cut in its image. A connected subgraph on at least
three vertices projecting to just two vertices is bipartite with two
colours. Each lifted piece is contained in a fixed blow-up of the
original piece, and hence abundant. To see this, duplicating a vertex
$t$ times raises the lower bound for part-respecting homomorphism
density to its $t$th power by Jensen's inequality applied to the
extension count. Noninjective maps have density $O(1/n)$ for each
fixed pattern. Finally, joining the pieces one at a time, the first
failure of abundance is a binary gluing with the required girth.
\end{proof}

\subsection*{Why the same obstruction cannot settle two vertices}

\begin{proposition}
Suppose two properly three-coloured graphs each satisfy
$\vartheta(\overline H)<3$, with $H$ denoting either graph.
If they are glued along two vertices of the same colour then the
result $G$ also has $\vartheta(\overline G)<3$.
\end{proposition}

\begin{proof}
By the \href{https://www2.math.ethz.ch/t3/fileadmin/math/ndb/00238/07403/Lovasz_eth_orth1.pdf}{strict vector colouring formulation of Lov\'asz theta},
the inequality is equivalent to the existence of a positive definite
Gram matrix with diagonal one and edge entries $-1/2$. Indeed, a
strict vector colouring with parameter below three has a common
edge inner product less than $-1/2$, and mixing with the identity
gives the required matrix. Conversely one can subtract a small
multiple of the identity and renormalize. Edgeless graphs also
satisfy the equivalence.

Choose such a matrix on each summand. Each has inner product less
than one between the two shared vertices. Mix each matrix with the
Gram matrix obtained by mapping the three colours to the vertices
of a unit regular simplex. The latter has value one between the
shared vertices, so the two mixtures can be made to agree there
while retaining positive definiteness. Identify the two common
vectors by an isometry and put the orthogonal complements of their
span in mutually orthogonal spaces. The union of the two families
with the shared pair identified is linearly independent, by projecting
a putative relation onto each orthogonal complement. Its Gram matrix
has the required entries.
\end{proof}

Indeed the theta maximization formula is the maximum entry sum over
positive semidefinite matrices supported on the diagonal and edges
with trace one. For three-coloured graphs the part-sum inequality
above bounds this maximum by three. Thus both inputs in GHIM's
Question~5.3 necessarily satisfy the strict inequality, by the host
construction above. The proposition rules out this particular
certificate after the gluing.

\subsection*{A positive case of the two-vertex question}

The following consequence of GHIM's operations allows different choices
of terminal in different components.

\begin{proposition}\label{next:twopos}
Let $H,F$ be triangle-abundant coloured graphs with designated pairs
of distinct vertices of the same common colour. Denote the pair in
$H$ by $u,v$. For every component $T$ of $H-\{u,v\}$, suppose at least
one of $N_H(u)\cap T$ and $N_H(v)\cap T$ uses at most one colour.
Then gluing $H$ to $F$ by identifying the designated pairs preserves
coloured triangle-abundance.
\end{proposition}

\begin{proof}
Start with $F$, denoting its two designated vertices also by $u,v$.
Attach one component at a time. Exchanging the names of the terminals
if necessary, assume $U=N_H(u)\cap T$ uses at most one colour.
The graph $H[T\cup\{v\}]$ is abundant, as a subgraph of $H$.
If $U$ is empty, attach this graph at $v$. To see that such a
one-vertex attachment is permitted, first add an auxiliary leaf at
$v$ of any different colour by GHIM's Theorem~2.7. Apply their
Theorem~2.9 to its edge, inserting $H[T\cup\{v\}]$ with an
additional isolated vertex of the leaf's colour, using $v$ and the
isolated vertex as singleton endpoint sets. Delete the isolated
vertex. Adding or deleting fixed isolated vertices preserves abundance,
since a triangle packing of size $\varepsilon n^2$ uses at least
$\varepsilon n$ vertices in each part.

If $U$ is nonempty, add a vertex $b$ of its colour adjacent to both
$u$ and $v$, by Theorem~2.7. Apply Theorem~2.9 to the edge $bv$,
inserting $H[T\cup\{v\}]$ with endpoint sets $U$ and $\{v\}$.
The operation deletes $bv$ and identifies the $|U|$ clones of $b$
with the vertices in $U$. Each inherits the edge to $u$. This adds
exactly the desired component and its edges to the terminals. The
iteration proves the proposition.
\end{proof}

In particular, each single direction in the counterexample can be
glued to an arbitrary abundant graph at \emph{any two} of its point
vertices. To verify this, take the following slightly more general
piece. Start with $K_{t,t}$ on $b_i,c_i$ for $1\le i\le t$ and
replace each diagonal edge $b_ic_i$ by a nonempty family of internally
disjoint two-edge paths with middle vertices of colour $A$. Mark two
of these middle vertices.

If both belong to the same index $i$, begin at the two terminals
of the given graph and add $b_i,c_i$ adjacent to both by Theorem~2.7.
If they belong to distinct indices $i,j$, first attach the two paths
\[
 u b_i c_j v,\qquad u c_i b_j v.
\]
Their union is an abundant six-cycle by GHIM's Theorem~4.3, since
the terminals repeat a colour, and Proposition~\ref{next:twopos}
applies to its two components after terminal deletion. In either
case, add all $B,C$ vertices of unmarked indices, retaining their
diagonal edges for now and including every required off-diagonal edge.
Each new neighbourhood at the time of addition is monochromatic.
Replace the remaining diagonal edges as in the single-direction
construction. Finally any additional middle vertices at marked indices
are obtained by duplicating a terminal and discarding any unwanted
edges from the duplicates. Thus two-terminal gluing works throughout
this family of pieces.

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\normalsize\raggedright\setlength{\itemsep}{5pt}
\bibitem{B} J. Baez, \emph{Hoffman--Singleton graph}, \href{https://math.ucr.edu/home/baez/visual_insight/20160201\%20-\%20Hoffman-Singleton\%20Graph.html}{Visual Insight}, 2016. Includes the pentagon and pentagram description attributed to N. Robertson.
\bibitem{Behrend} F. A. Behrend, \emph{On sets of integers which contain no three terms in arithmetical progression}, Proc. Natl. Acad. Sci. USA 32 (1946), 331--332.
\bibitem{2310.18202} António Girão, Eoin Hurley, Freddie Illingworth, Lukas Michel, \emph{Abundance: Asymmetric Graph Removal Lemmas and Integer Solutions to Linear Equations}. \arx{2310.18202} (2023). \href{https://doi.org/10.1112/jlms.70015}{J. London Math. Soc., e70015}.
\bibitem{2202.07567} Lior Gishboliner, Asaf Shapira, \emph{Hypergraph removal with polynomial bounds}. \arx{2202.07567} (2022).
\bibitem{2301.07693} Lior Gishboliner, Asaf Shapira, Yuval Wigderson, \emph{An efficient asymmetric removal lemma and its limitations}. \arx{2301.07693} (2023).
\bibitem{CG} R. Connelly and S. J. Gortler, \emph{Iterative universal rigidity}, \arx{1401.7029}.
\bibitem{KMS} D. Karger, R. Motwani and M. Sudan, \emph{Approximate graph coloring by semidefinite programming}. J. ACM \textbf{45} (1998), 246--265.
\bibitem{Lovasz} L. Lov\'asz, \emph{On the Shannon capacity of a graph}. IEEE Trans. Inform. Theory \textbf{25} (1979), 1--7.
\bibitem{2109.03946} James Melbourne, Cyril Roberto, \emph{Quantitative form of Ball's Cube slicing in \textrm{\normalfont$\mathbb R^n$} and equality cases in the min-entropy power inequality}. \arx{2109.03946} (2021).
\bibitem{HS} A. J. Hoffman and R. R. Singleton, \emph{On Moore graphs with diameters 2 and 3}, IBM J. Res. Dev. 4 (1960), 497--504.
\bibitem{2607.21640} Shuang Sun, Yan Wang, Yuyao Yang, Jiasheng Zeng, \emph{Compactness of abundance in asymmetric hypergraph removal lemmas}. \arx{2607.21640} (2026).
\bibitem{RS} I. Z. Ruzsa and E. Szemer\'edi, \emph{Triple systems with no six points carrying three triangles}, Combinatorics (Keszthely, 1976), Vol. II, 939--945, 1978.
\bibitem{pnp-P000082} \projectref{P000082}{A quantitative Varnavides theorem for invariant equations}{}
\end{thebibliography}
\end{document}